\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Minimax Dice prediction with and without an area histogram},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbb{R}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Minimax Dice prediction]{Minimax Dice prediction with and without an area histogram}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For arbitrary dependent pixel labels with given marginals, we determine the least expected Dice score of any fixed mask by a polynomial linear program. In every minimizing law the true hits inside the mask are nested. Without an area constraint, private randomization cannot improve the best singleton prediction. With a given area histogram its advantage can grow linearly in the number of pixels. Top marginals are deterministic minimax in both models.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Nested hits and a polynomial program without an area law & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & When a private singleton draw has no advantage & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & Optimal deterministic masks for every fixed size & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Randomized masks and a linear multiplicative gap & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Dice segmentation and multilabel $F_1$ use the same ratio. Conditional inclusion probabilities given the true size yield the Bayes weights \cite{w,d}. Adversarial metric optimization is developed in \cite{f}. Our ambiguity set retains the pixel and area margins of the missing table. A swap between two rows of that table explains the robustness of ranking by pixel probabilities.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\title in {0/{before},6/{after}}{
 \node at (\x+1.75,2.15){\title};
 \foreach \j in {0,...,3}{
 \draw[ash!45] (\x+\j,0) rectangle ++(.82,1.6);
 \draw[ash!45] (\x+\j,.8)--++(.82,0);}
 \node[left] at (\x,1.2){$i$};
 \node[left] at (\x,.4){$j$};}
\foreach \x/\u/\v in {0/.45/.20,1/.63/.42,2/.2/.42,3/.55/.3,6/.20/.45,7/.42/.63,8/.42/.2,9/.3/.55}{
 \fill[sea!70] (\x,.8) rectangle ++(.82,\u);
 \fill[rust!72] (\x,0) rectangle ++(.82,\v);}
\draw[flow] (4,1.6)--(5.25,1.6);
\draw[hot,-{Stealth}] (6.4,.39)--++(0,.74);
\draw[hot,-{Stealth}] (7.4,.51)--++(0,.87);
\draw[hot,-{Stealth}] (9.4,.49)--++(0,.8);
\end{tikzpicture}
\caption{Swap the two pixel rows. The displaced mass can be moved upwards within columns until the original row sums return. This only decreases the score charged to the lower row. The bars show the swap before repair.}\label{fig:key}
\end{figure}
\endgroup
\section{An exchange against the adversary}
Write $Y\subseteq\{1,\ldots,n\}$, $p_i=\Pr(i\in Y)$ and $q_s=\Pr(|Y|=s)$. Assume these data are compatible. A nonempty prediction $A$ earns $2|A\cap Y|/(|A|+|Y|)$. The adversary sees the prediction rule but not the independent draw.

Order pixels so $p_1\ge\cdots\ge p_n$. Define $\mathcal T$ by
\[
 \sum_s x_{is}=p_i,\qquad \sum_i x_{is}=s q_s,\qquad 0\le x_{is}\le q_s .
\]
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
For masks of size $k\ge1$ the deterministic minimax value is
\[
 \min_{x\in\mathcal T}\sum_{i\le k}\sum_s \frac{2x_{is}}{k+s}.
\]
The first $k$ pixels attain it. The same ordering works with any nonnegative coefficients $c_{ks}$ replacing $2/(k+s)$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Necessarily $x_{is}=\Pr(i\in Y,|Y|=s)$ satisfies these constraints. Conversely each column divided by $q_s>0$ belongs to the convex hull of size-$s$ indicators. Indeed two fractional entries admit opposite perturbations, and integrality of the sum excludes a lone fractional entry. Sample the size first and use this decomposition conditionally.

Compare masks differing only at $i,j$ with $p_i\ge p_j$. Start with any feasible attack against the mask containing $i$. Swap the two rows, so the mask containing $j$ now earns precisely the former score. To restore the margins transfer $p_i-p_j$ from row $j$ to $i$ within columns. Available room is
\[
 \sum_s\min(x_{is},q_s-x_{js})\ge\sum_s(x_{is}-x_{js})=p_i-p_j,
\]
using the original entries. The transfers preserve each column sum and only decrease the new score. Minimizing proves the comparison. Repeated exchange proves the claim.
\end{proof}

\section{Paying for private randomization}
Put $z_i(x)=\sum_s 2x_{is}/(k+s)$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
The randomized value at size $k$ equals
\[
 \min_{x\in\mathcal T,\,t\in\R} kt+\sum_i(z_i(x)-t)_+ .
\]
It can strictly exceed the value in Theorem A.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
A randomized mask is represented by inclusion weights in $[0,1]$ summing to $k$, by the same vertex argument. The payoff is bilinear on two compact polytopes. Finite minimax interchanges the players, after which the best response sums the largest $k$ of the $z_i$. The display equals this sum by taking the $k$th largest as $t$, and dominates it at every $t$. Auxiliary variables above zero and above each $z_i-t$ give the linear program.

Let $n=3$, $p_i=1/2$ and $q_1=q_2=1/2$. For a fixed singleton the adversary includes it only at size two, filling the remaining slots uniformly. This gives the minimum $1/3$. A uniform random singleton earns $(1/3+4/9)/2=7/18$ under every law. Uniform truth conditional on size holds every singleton to that value.
\end{proof}\begin{corollary}\label{cor:extra}
For singleton masks and positive deterministic value the largest possible ratio of randomized to deterministic value grows linearly in $n$.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:extra}
Write $p=\max_i p_i$. The deterministic value is at least $2p/(n+1)$ while every randomized value is at most $p$. For a converse take $2\le b<n$, set $p=1/(n+1-b)$ and give all pixels this probability. Let $q_b=p$, $q_1=1-p$. Against a fixed singleton include that pixel precisely at size $b$, filling all other positions uniformly. Each other pixel then has probability
\[
 \frac{p(b-1)+1-p}{n-1}=p.
\]
Thus the deterministic value is $2p/(b+1)$, since no larger size is allowed. A uniform random singleton earns $[(1-p)+2pb/(b+1)]/n$ against every truth, also an upper bound by uniform truth at each size. The ratio is $[(n-b)(b+1)+2b]/(2n)$. Taking $b=\lfloor n/2\rfloor$ gives the assertion.
\end{proof}

\section{When the area law is unknown}

Now prescribe only $p_i$. By Theorem A the same top-$k$ mask is optimal for each compatible area distribution. Taking an infimum over that distribution proves the deterministic ordering again. To compute the value we can do more than optimize over histograms.

Fix a mask $A$ of size $k>0$ and put $H=|Y\cap A|$, $O=|Y\setminus A|$. The payoff
\[
 f(h,o)=2h/(k+h+o)
\]
is strictly concave in $h$ and convex in $o$. The two curvatures lead to different constructions. Relabel the pixels in $A$ so their probabilities are $r_1\ge\cdots\ge r_k$, and put $r_0=1,r_{k+1}=0$, $m_h=r_h-r_{h+1}$.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
In every minimizing law, the hits within $A$ are almost surely a prefix of this ordering. Let $F_h$ interpolate $f(h,j)$ linearly at the integers $0\le j\le n-k$. The minimum is
\[
 \min_{x}\sum_{h:m_h>0}m_h F_h\left(\sum_{i\notin A}x_{ih}/m_h\right),
 \quad 0\le x_{ih}\le m_h,\qquad \sum_h x_{ih}=p_i\ (i\notin A).
\]
It is computable by linear programming. An optimizer exists with at most two adjacent outside counts for each $h$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
An optimum exists on the finite probability simplex. Suppose two positive atoms have incomparable hit sets, of sizes $h,h'$ and outside counts $o,o'$. Move one hit present only in the first atom to the second, on equal portions of their probability masses. This preserves every marginal. One can also perform the reverse move using a different hit present only in the second. The sum of the two changes per unit mass is
\begin{align*}
 &f(h-1,o)+f(h+1,o)-2f(h,o)\\
 &\quad+f(h'-1,o')+f(h'+1,o')-2f(h',o')<0 .
\end{align*}
One change is strictly improving. Thus all hit sets form a chain. Their marginals determine it, including simultaneous entry of tied pixels, and $\Pr(H=h)=m_h$.

Set $x_{ih}=\Pr(i\in Y,H=h)$ for outside pixels. Conditional Jensen gives the displayed lower bound. Conversely in each row $h$ of positive mass put $u_i=x_{ih}/m_h$ and $s=\sum u_i$. The cube cut by $\lfloor s\rfloor\le\sum y_i\le\lceil s\rceil$ has only binary vertices. Two fractional coordinates permit opposite perturbations and a lone fractional coordinate leaves both integer bounds slack. Decompose $u$ on these vertices and draw the outside set accordingly. This attains equality. The epigraph of each $F_h$ uses its consecutive chord lines, or a constant for an empty outside set.
\end{proof}

More generally the same argument applies to any reward strictly discretely concave in hits and discretely convex in false negatives, with no ordering assumption on its increments. The prefix conclusion concerns a fixed predicted set.

\section{A reversal in the value of information}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
Without a prescribed area law, the randomized and deterministic singleton values coincide. If $p=\max p_i>0$, let $G$ interpolate $2/(1+j)$ at $j=1,\ldots,n$. Their value is
\[
 p G\left(\sum_i p_i/p\right).
\]
For $n=1$ use $G(1)=1$, and for $p=0$ the value is zero.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Condition on the highest-probability pixel being present. The mean true size there is at most $\sum_i p_i/p$, giving the lower bound by convexity and monotonicity. Conversely, outside this event of probability $p$ let the entire set be empty. Inside it include the maximizing pixel and draw the others with conditional marginals $p_i/p$, rounding the total to adjacent integers as in Theorem C. This gives equality. Every other singleton scores pointwise at most as much under this same law, so randomization cannot help.
\end{proof}

In the three-pixel example of Theorem B the free-area adversary uses the full set or the empty set with equal probabilities. The common value becomes $1/4$. Fixing the histogram rules out both of these atoms and separates the two decision classes.
\Needspace{6\baselineskip}\section{Questions}
For $k>1$ what is the sharp randomization advantage without any area data? Which conditional dependence restrictions permit a polynomial algorithm for the worst Dice score when the area is monitored separately on two overlapping regions?
\section*{Private randomization under a size cap}
Let $D_B(p,q)$ and $R_B(p,q)$ be the deterministic and randomized
minimax Dice values when the prediction may have any size from $1$
to $B\le n$. In the second game the size itself may be private.
The adversary chooses one table in $\mathcal T$ against the whole
distribution of predictions. The issue is what can be gained by mixing
the size-specific strategies of Theorem~\ref{thm:B} against this
common table.
Put
\[
 G_{n,B}=\sup_{p,q:\,D_B(p,q)>0} R_B(p,q)/D_B(p,q)
\]
over compatible data. The two-area construction of
Corollary~\ref{cor:extra} suggests testing $b$ near $n/2$ when
$B\ll n$. Its large masks can hide every pixel of a fixed prediction
while the singleton outcomes reward spreading the prediction.

\begin{slateconjecture}
There is an absolute $C<\infty$ such that, simultaneously for all
$1\le B\le n$,
\[
 \left|G_{n,B}-\frac{n}{4(B+1)}\right|\le C .
\]
In particular the randomization advantage stays bounded when all
sizes are available, and its leading coefficient for $B=o(n)$ is
universal.
\end{slateconjecture}

\begin{slatequestion}
For $0<\varepsilon<1$, is there an $m(\varepsilon)$ independent
of $n,B,p,q$ such that a policy supported on at most $m(\varepsilon)$
distinct prediction sizes guarantees $(1-\varepsilon)R_B(p,q)$?
Randomization within each size is unrestricted.
\end{slatequestion}

\begin{slatequestion}
Suppose $p$ is known and only independent draws of the area from
$q$ are available. At $B=n$ and $\sum_i p_i\ge\eta n$ for fixed
$0<\eta<1$, how many draws are necessary and sufficient to return,
with probability at least $0.9$, a rule guaranteeing
$(1-\varepsilon)R_n(p,q)$ against every compatible law?
Can the sample bound be independent of the number of pixels?
\end{slatequestion}

\end{document}